\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}

\hypersetup{
  pdftitle={Effective band-phase suppression in deterministic integer factorization},
  pdfauthor={Artur Korb},
  pdfkeywords={integer factorization, exceptional zeros, finite moment certificates, convolution density, time-space analysis}
}

\title{\textbf{Effective band-phase suppression in deterministic integer factorization}}
\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint V, working draft 1.3; not peer reviewed). No Lean kernel verification or independently audited formal supplement is claimed for this manuscript.}}
\date{20 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove an effective approximation for twisted prime sums on the band
$[\sqrt{B},B]$ at polynomial conductors, allowing a possible real exceptional
zero. Its negative contribution is separated from the principal main term by a
uniform phase-loss inequality. Truncation estimates for the exponential series,
combined with an integrated multiplicative large sieve, give common conductor
weights of polynomial total mass whose mass on every fixed polynomial conductor
range decreases faster than any power of the degree parameter. Relative to the
effective density, smoothing and large-conductor estimates in Preprint~I
\cite{Korb26}, these bounds establish an effective form of its smooth-window
distribution estimate, without a lower bound from Siegel's theorem on the
distance of an exceptional real zero from one. The corresponding effectivity of
the time--space theorem of \cite{Korb26} is a corollary conditional on its
remaining arguments. Supplementary results concern finite masked quadratic
moment certificates, absolute approximation of a convolution density, and
specified mathematical resource models. The estimates are effective in the
sense of computable constants and thresholds, not explicit numerical values for
the thresholds.
\end{abstract}

\section{Introduction}

A real zero of a Dirichlet $L$-function very close to one can obstruct
effective estimates for the distribution of primes. One approach is to exclude
such a zero using a lower bound on its distance from one; another is to retain
its contribution explicitly and exploit the sign of its residue. For
exponential polynomials of weighted twisted prime sums, the second approach
permits a useful estimate: over a continuous logarithmic band no single real
frequency can align a negatively signed exponential integral with the positive
real axis without a quantitative loss.

This paper establishes that loss and its consequences. Section~2 proves the
phase inequality, the stability of a truncated exponential polynomial, and an
abstract integrated estimate. Theorems~3.1 and~3.3 apply these results to
prime-band sums and to common conductor weights, respectively. Section~4 proves
the transfer to the distribution estimate~(D1) of Preprint~I \cite{Korb26} from
individually specified effective analytic inputs. The consequent effectivity of
the factorization result of \cite{Korb26} is stated relative to its remaining
arguments.

Let $N \ge 2$, $L = \ln N$ and
$L_N[\alpha,c] = \exp((c + o(1)) L^{\alpha} (\ln L)^{1-\alpha})$ as $N$ tends
to infinity. For the finite and numerical aspects of arithmetic estimates,
Appendix~A develops a masked quadratic moment criterion that needs only a
bounded second moment, not a variance tending to zero. Appendix~B proves
uniform complex block bounds and absolute finite-precision Taylor estimates for
a convolution density. Appendices~C and~D give results in precisely defined
resource and structural models. These supplementary statements do not require
the analytic conclusions of Sections~2--4.

\subsection{Effectivity and scope}

Throughout, an effective bound $O_{J,D}(f(d))$ means that one can in principle
compute a constant and a sufficient lower threshold for $d$ from the fixed
parameters (and the constants in the cited effective inputs). It does not mean
that a numerical threshold is tabulated here, or that its value is small. We
use explicit elementary constants where indicated, while leaving the classical
analytic constants in effective asymptotic form. No numerical onset estimate
for the complete algorithm of \cite{Korb26} is asserted.

The central analytic estimates are proved from classical effective zero-free
regions and large-sieve theory; the distribution and complexity corollaries
have the additional dependencies stated in Section~4. A finite-moment assertion
is not a proof of an arithmetic application without its moment hypotheses, and
an inequality in an abstract cost model is not a lower bound for all
factorization algorithms.

\section{Phase suppression on a continuous band}

We begin with a uniform inequality on a continuous band and estimates for a
truncated exponential series. Proposition~2.3 gives the resulting integrated
attenuation for abstract complex sums; Section~3 verifies its hypotheses for
twisted prime sums.

\subsection{Uniform band-phase inequality}

\medskip\noindent\textbf{Lemma 2.1 (band-phase loss).} For real
$\alpha \ge 14$, $\delta \ge 0$ and $\theta \in \mathbb{R}$, define
\[
  \Lambda(\alpha) = \int_{1/2}^{1} e^{\alpha y}\,\frac{\mathrm{d}y}{y},
  \qquad
  Z(a,\theta) = \int_{1/2}^{1} e^{(a + i\theta)y}\,\frac{\mathrm{d}y}{y}.
\]
Then
\[
  \Lambda(\alpha) + \operatorname{Re} Z(\alpha - \delta, \theta)
  \ge \frac{\Lambda(\alpha)}{5\alpha^2}.
\]

\begin{proof}
Write $\Delta$ for the left-hand side. On $[1/2,1]$,
\begin{align*}
  e^{\alpha y} + e^{(\alpha - \delta)y}\cos(\theta y)
  &= e^{\alpha y} - e^{(\alpha - \delta)y} \\
  &\quad + e^{(\alpha - \delta)y}(1 + \cos(\theta y)).
\end{align*}
Both terms on the right are nonnegative. If $\delta \ge \alpha^{-2}$, then
\[
  1 - e^{-\delta y} \ge 1 - e^{-1/(2\alpha^2)} \ge \frac{1}{4\alpha^2}.
\]
Here $1 - e^{-x} \ge x/2$ for $0 \le x \le 1$, by integration of
$e^{-t} \ge 1 - t$. Thus $\Delta \ge \Lambda(\alpha)/(4\alpha^2)$.

Suppose now that $\delta < \alpha^{-2}$. The inequality
$e^{-1/196} \ge 1 - 1/196 > 99/100$ and $1/y \ge 1$ give
\[
  \Delta \ge \frac{99}{100} \int_{1/2}^{1} e^{\alpha y}(1 + \cos(\theta y))\,\mathrm{d}y.
\]
Also $\Lambda(\alpha) < 2e^{\alpha}/\alpha$. If $|\theta| \le \pi/2$, the
cosine is nonnegative on the band. This gives
$\Delta \ge (99/200)\Lambda(\alpha)$.

For $|\theta| > \pi/2 > 3/2$, direct integration of the cosine gives
\[
  \int_{1/2}^{1} e^{\alpha y}(1 + \cos(\theta y))\,\mathrm{d}y
  \ge \frac{e^{\alpha}}{\alpha}\!\left(
    1 - e^{-\alpha/2} - \frac{1 + e^{-\alpha/2}}{\sqrt{1 + \theta^2/\alpha^2}}
  \right).
\]
The polynomial identity
\[
  (\alpha^2 - 1)^2(4\alpha^2 + 9) - 4\alpha^6 = \alpha^4 - 14\alpha^2 + 9 > 0
\]
for $\alpha \ge 14$ implies $1/\sqrt{1 + \theta^2/\alpha^2} < 1 - \alpha^{-2}$.
Furthermore $\alpha^2 e^{-\alpha/2}$ decreases for $\alpha \ge 4$ and
$e^7 > \sum_{j=0}^{8} 7^j/(j!) = 4605383/5760 > 4 \cdot 14^2$. Therefore
$4\alpha^2 e^{-\alpha/2} < 1$, and the preceding bracket is at least
\[
  \frac{1}{\alpha^2} - 2e^{-\alpha/2} + \frac{e^{-\alpha/2}}{\alpha^2}
  \ge \frac{1}{2\alpha^2}.
\]
It follows that $\Delta > 99\Lambda(\alpha)/(400\alpha^2) > \Lambda(\alpha)/(5\alpha^2)$,
proving the lemma.
\end{proof}

The sign in this statement is essential: it is an estimate on the real part of
a \emph{negative} band integral. It requires no lower bound for $\delta$ other
than nonnegativity.

\subsection{Truncated exponential estimates}

Let $d \ge 100$ be an integer and $j$ an integer satisfying
$3950d \le j \le 4130d$. The solution $\alpha_j > 0$ of
$\int_{1/2}^{1} e^{\alpha_j y}\,\mathrm{d}y = j$ exists and is unique by strict
monotonicity and continuity of the integral. Set
$\Lambda_j = \Lambda(\alpha_j)$ and put
\[
  P_d(z) = \sum_{3500d \le k \le 10000d} \frac{z^k}{k!}.
\]
Then $j \le \Lambda_j \le 2j$. Also $\alpha_j > 14$ (the defining integral at
$14$ is less than $e^{14}/14 < 3^{14}/14 < 395000$). Uniformly for these $j$,
the equation $e^{\alpha_j}(1 - e^{-\alpha_j/2}) = j\alpha_j$ yields
$\alpha_j = \ln d + O(\ln\ln d)$, with effective constants. Indeed the factor
in parentheses is bounded above and below by positive constants, so
$\alpha_j = \ln j + \ln\alpha_j + O(1)$; for large $j$, this first gives
$\alpha_j = O(\ln j)$ and then the stated estimate.

\medskip\noindent\textbf{Lemma 2.2 (truncation and stability).} Suppose
$z,w \in \mathbb{C}$, $|z|, |w| \le \Lambda_j + 1$ and
$|w - z| \le \varepsilon$, where $\varepsilon \ge 0$. Then
\begin{align*}
  |P_d(z)| &\le |z|^2 e^{|z|}, \\
  |P_d(w) - P_d(z)| &\le 2e\varepsilon(|z|^2 + \varepsilon^2)e^{\Lambda_j}, \\
  |P_d(z)| &\le e^{\operatorname{Re} z} + 2e^{\Lambda_j - 25d}.
\end{align*}

\begin{proof}
The first inequality follows by bounding $k!$ below by $(k-2)!$. For the
second, put $M = \max(|z|,|w|)$. The identity for the difference of two powers
gives $|w^k - z^k| \le k\varepsilon M^{k-1}$. Since $k \ge 3$, summing after
division by $k!$ gives $\varepsilon M^2 e^M$. Use $M \le \Lambda_j + 1$ and
$M^2 \le (|z| + \varepsilon)^2 \le 2(|z|^2 + \varepsilon^2)$.

For the third inequality let $r = \Lambda_j + 1$, $K_- = 3500d$,
$K_+ = 10000d$, and define $g(x) = 1 - x + x\ln x$ for $x > 0$. Direct
integration of $g'(x) = \ln x$ gives
\[
  g(x) \ge
  \begin{cases}
    (1 - x)^2/2 & \text{if } 0 < x \le 1, \\
    (x - 1)^2/(2x) & \text{if } x \ge 1.
  \end{cases}
\]
For the first case use $-\ln u \ge 1 - u$ for $u \le 1$; for the second use
$\ln u \ge (u - 1)/x$ when $1 \le u \le x$. A geometric tilt of the exponential
series gives
\[
  \sum_{k < K_-} \frac{r^k}{k!} \le \exp(r - r g(K_-/r)),
  \qquad
  \sum_{k > K_+} \frac{r^k}{k!} \le \exp(r - r g(K_+/r)).
\]
To see this explicitly, for the lower sum choose $\lambda = K_-/r < 1$, use
$\lambda^k \ge \lambda^{K_-}$ and sum the exponential series at $\lambda r$;
for the upper sum take $\lambda = K_+/r > 1$ and use
$\lambda^k \ge \lambda^{K_+}$.

Since $3950d \le r \le 8261d$, the lower tilt saves at least
\[
  \frac{(r - K_-)^2}{2r} \ge \frac{450^2}{7900}\,d > 25.6d,
\]
where $(r - K_-)^2/r$ increases for $r \ge K_-$. The upper tilt saves at least
\[
  \frac{(K_+ - r)^2}{2K_+} \ge \frac{1739^2}{20000}\,d > 151d.
\]
As $d \ge 100$, both tails are bounded by $e^{\Lambda_j - 25d}$. Subtract them
from the exponential series $e^z$ and use the triangle inequality.
\end{proof}

\subsection{Abstract integrated attenuation}

\medskip\noindent\textbf{Proposition 2.3 (integrated attenuation).} Let $I_d$
be a finite index set. For each $\ell \in I_d$, associate an integer
$j_\ell \in [3950d, 4130d]$, a bounded interval $T_\ell \subset \mathbb{R}$,
and a measurable function $S_\ell : T_\ell \to \mathbb{C}$. Suppose that the
following hold for all sufficiently large $d$:
\begin{itemize}
\item $|S_\ell(t)| \le \Lambda_{j_\ell} + 1$.
\item Either $|S_\ell(t)| \le 1$ throughout its interval, or there are
  $\delta_\ell \ge 0$ and a real measurable function $\theta_\ell(t)$ with
  $|S_\ell(t) + Z(\alpha_{j_\ell} - \delta_\ell, \theta_\ell(t))| \le 1$
  throughout that interval.
\item For a fixed $A_0$, the total square integral satisfies
  $\sum_{\ell \in I_d} \int_{T_\ell} |S_\ell(t)|^2\,\mathrm{d}t \le d^{A_0}$.
\end{itemize}
Then for every fixed $D > 0$,
\[
  \sum_{\ell \in I_d} e^{-\Lambda_{j_\ell}}
  \int_{T_\ell} |P_d(S_\ell(t))|\,\mathrm{d}t = O_D(d^{-D}).
\]
On replacing each $S_\ell$ by a measurable $S'_\ell$ with uniform absolute
difference at most $\varepsilon \ge 0$ and
$|S'_\ell| \le \Lambda_{j_\ell} + 1$, the same conclusion follows if
$\varepsilon$ and $\varepsilon^3 \sum_\ell |T_\ell|$ both decay
superpolynomially in $d$. Here $|T_\ell|$ denotes interval length. All the
implications are effective whenever the hypotheses and their thresholds are
effective.

\begin{proof}
In the first alternative the quadratic prefactor gives
\[
  e^{-\Lambda_j}|P_d(S)| \le e^{1 - \Lambda_j}|S|^2.
\]
In the second, Lemma~2.1 gives
$\operatorname{Re} S \le \Lambda_j - \Lambda_j/(5\alpha_j^2) + 1$. The upper
bound from truncation, together with $\Lambda_j \ge 3950d$ and
$d/\alpha_j^2 \to \infty$, shows that for all large $d$,
\[
  e^{-\Lambda_j}|P_d(S)| \le 2e^{-700d/\alpha_j^2}.
\]
For $|S| > 1$, multiply this bound on the right by $|S|^2$; for $|S| \le 1$,
apply the first, quadratic estimate instead. Thus either alternative gives an
integrand bounded by $2e^{-700d/\alpha_{\max}^2}|S|^2$, where
$\alpha_{\max} = \max_{3950d \le j \le 4130d}\alpha_j$. The square-integral
hypothesis then implies the result since $\alpha_{\max} = O(\ln d)$ and
$d/\ln^3 d \to \infty$.

The perturbation inequality contributes at most
$2e\varepsilon d^{A_0} + 2e\varepsilon^3 \sum_\ell |T_\ell|$ to the total
normalized integral; both terms decay faster than every power of $d$ under the
extra hypotheses.
\end{proof}

\section{Effective prime-band estimates and conductor weights}

\subsection{Approximation at polynomial conductors}

We specialize the analytic estimates of Section~2 to the parameter regime of
Section~10 of \cite{Korb26}. The exceptional term will be retained in the
approximation. We use the effective classical zero-free region with its
possible simple real exceptional zero, the effective Vinogradov--Korobov
regions for Dirichlet functions and the zeta function
\cite[(3.3) and (1.1)]{Khale24}, and the classical local logarithmic-derivative
and truncated Perron estimates \cite{Davenport}. No lower bound for the
distance of an exceptional real zero from one is needed.

Let $d \ge 100$ be an integer, $K = d\ln d$,
$10^{13}K \le b \le 10^{18}K$, $B = e^b$, $T = B^{1/3}$ and $H = B^{1/20}$. Let
$\mathcal{J}$ denote the primes in $[\sqrt{B},B]$. For $3950d \le j \le 4130d$
use the previously defined $\alpha_j,\Lambda_j$ and set
$\sigma_j = 1 - \alpha_j/b$. For a primitive Dirichlet character $\xi$ of
conductor $h$ (including conductor one) let
\[
  S_{\xi,j}(t) = \sum_{p \in \mathcal{J}} \xi(p) p^{-\sigma_j + it},
  \qquad
  Z_j(t) = Z(\alpha_j, bt).
\]

\medskip\noindent\textbf{Theorem 3.1 (effective prime-band alternatives).}
\emph{For each fixed $J, D > 0$, uniformly for $h \le d^J$, all indicated $j$
and $|t| \le T$, the following alternatives hold, with effective error
constants and thresholds:}
\begin{itemize}
\item \emph{For conductor one, $S_{1,j}(t) = Z_j(t) + O_{J,D}(d^{-D})$.}
\item \emph{For each nonprincipal primitive character there is either the
  approximation $S_{\xi,j}(t) = O_{J,D}(d^{-D})$ throughout the frequency
  range, or there is a simple real zero $\beta$ of its Dirichlet function, and
  throughout that range}
\[
  S_{\xi,j}(t) = -Z(\alpha_j - (1 - \beta)b, bt) + O_{J,D}(d^{-D}).
\]
\end{itemize}
\emph{The choice of alternative depends on the character and the scale, not on
$t$ or $j$.}

\begin{proof}
Write $w = b^{-3/4}$ and $U = B^4$. For sufficiently large $d$, the effective
zero-free regions exclude nonreal zeros in the rectangle with real part at
least $1 - 2w$ and absolute imaginary part at most $3U$. In fact, above height
ten the reciprocal of the zero-free width is bounded by a constant times
$\ln(2h) + (\ln(3U))^{2/3}(\ln\ln(3U))^{1/3} = o(b^{3/4})$, uniformly for
$h \le d^J$. At lower heights the classical effective width is of order
$1/\ln(12h)$, again larger than $2w$ for effectively large $d$. It allows only
a possible simple real zero of a real primitive character. For the zeta
function the corresponding region has no zero. These statements require only
per-character uniqueness of the possible exception, not uniqueness across the
whole family of conductors. There is no primitive nonprincipal character of
conductor two.

For $\sqrt{B} \le x \le B$ a half-integer initially, apply truncated Perron
inversion on the segment with real part $c = 1 + 1/b$ and heights $-U$ and $U$
to the series $-L'_\xi(s - it)/L_\xi(s - it)$. Its coefficients are
$\Lambda_{\mathrm{vM}}(m)\xi(m)m^{it}$, where $\Lambda_{\mathrm{vM}}$ is the
von Mangoldt function. The error is bounded by a constant times
\[
  \frac{1}{U} \sum_{m \ge 2} \frac{(\ln m)(x/m)^c}{|\ln(x/m)|}
  = O\!\left(\frac{x b^2}{U}\right).
\]
For $m$ outside $(x/2, 2x)$ this follows from absolute convergence and
$x^c \le ex$; the series $\sum_{m \ge 2} (\ln m) m^{-c}$ is $O(b^2)$ by
integral comparison. Inside the interval, the logarithm in the denominator has
absolute value bounded below by a constant times $|x - m|/x$. The distances
from a half-integer are at least $1/2$, and their reciprocal sum is $O(b)$.
These estimates prove uniformity of the truncation error in $t$.

If no exceptional zero lies to the right of $1 - 3w/2$, shift the contour to
real part $1 - w$. Otherwise shift it to real part $1 - 7w/4$, crossing just
the exceptional zero (translated to imaginary part $t$). In the first case any
exceptional zero is at least $w/2$ from the new vertical line; in the second
the exceptional zero is at least $w/4$ to its right and every other zero in the
rectangle is at least $w/4$ to its left. The pole of the principal function is
crossed and handled separately. On both horizontal segments, the translated
exceptional zero or pole is far in imaginary part because $|t| \le T = o(U)$.
All other locally relevant zeros are separated horizontally by at least $w/4$.
The local logarithmic-derivative formula and local zero count at shifted
heights of size at most $U + T + 1$ now give an effective bound
$O_J(b/w) = O_J(b^{7/4}) = O_J(b^3)$ on the three new edges. Here the local
zero count and the regular term in that formula are
$O(\ln(2h(3 + U + T))) = O_J(b)$; the pole term for the principal function
satisfies the same bound on these edges. The zero-free rectangle includes the
unit margin for the local formula.

Integration of $x^s/s$ on the new vertical edge costs
$O_J(x b^4 \exp(-b^{1/4}/2))$, since $\ln x \ge b/2$ and the integral of
$1/|s|$ up to height $U$ is $O(b)$. The two horizontal integrals cost
$O_J(x b^3/U)$. A principal pole contributes $+x^{1+it}/(1+it)$, whereas the
simple exceptional zero contributes $-x^{\beta+it}/(\beta+it)$: the signs are
opposite for the negative logarithmic derivative. Thus, writing
$A_\xi(x,t) = \sum_{m \le x} \Lambda_{\mathrm{vM}}(m)\xi(m)m^{it}$, we have
\[
  A_\xi(x,t) = R_\xi(x,t) + O_J(x b^4 \exp(-b^{1/4}/2)),
\]
where $R_\xi$ is the positive pole term, zero, or the negative zero term
according to the three cases above. Allowing an arbitrary real endpoint changes
the summatory function by $O(b)$ upon passage to a neighboring half-integer
(with an immaterial unit enlargement of the initial interval). The derivative
in $x$ of either residue expression has modulus at most one, so the change in
that expression is also bounded. These errors are absorbed for the present
range of $x$.

Prime powers of exponent at least two contribute $O(\sqrt{x}\,b^2)$, which is
absorbed in the error. Partial summation with the \emph{real} weight
$f(x) = x^{-\sigma_j}/\ln x$ gives the prime-band sum. No derivative in this
step acts on the oscillatory twist. For example $f(x)R'_\xi(x,t)$ in the
exceptional case is $-x^{\beta - 1 - \sigma_j + it}/\ln x$, with the residue
denominator canceled by differentiation. Substitution $x = B^y$ transforms the
integral of that term into $-Z(\alpha_j - (1 - \beta)b, bt)$. The principal
term gives $Z_j(t)$, and the zero case has no main integral. Uniformly
$\sigma_j$ lies in $(0,1)$ for large $d$. The boundary contributions from the
error and the integral of $x|f'(x)|$ are bounded using
$x^{1 - \sigma_j} \le e^{\alpha_j}$ and
$\int_{\sqrt{B}}^{B} \mathrm{d}x/(x\ln x) = \ln 2$. Even allowing an extra
factor of $b$, the resulting error is
$O_J(e^{\alpha_j} b^5 \exp(-b^{1/4}/2))$. Inclusion or exclusion of an endpoint
prime changes the result by at most $O(e^{\alpha_j} B^{-1/2})$. Since
$e^{\alpha_j} = O(d^2)$, both bounds are effectively smaller than any fixed
negative power of $d$.
\end{proof}

\noindent\textbf{Consequence for all conductors.} At $t = 0$ the conductor-one
approximation gives $S_{1,j}(0) \le \Lambda_j + 1$ for effectively large $d$.
The triangle inequality therefore gives the same bound on $|S_{\xi,j}(t)|$ for
every conductor and every real $t$, and also after removal of any subset of the
primes. No uniform nonprincipal approximation at large conductors is required
for this norm bound.

\subsection{An effective integrated estimate and common weights}

We use the classical multiplicative large sieve \cite{Harcos}: for coefficients
$a_m$ supported in an interval of at most $V$ integers, the sum of
$|\sum_m a_m \xi(m)|^2$ over primitive characters of conductor at most $Q$ is
$O((V + Q^2)\sum_m |a_m|^2)$, with an absolute effective constant. In
particular it applies to intervals not starting at one.

\medskip\noindent\textbf{Lemma 3.2 (integrated square bound).} \emph{For each
indicated $j$,}
\[
  \sum_{h \le H} \sideset{}{^*}\sum_{\xi \bmod h}
    \int_{-T}^{T} |S_{\xi,j}(t)|^2\,\mathrm{d}t
    = O(e^{2\alpha_j} b^2),
  \qquad
  \int_{\mathbb{R}} |Z_j(t)|^2\,\mathrm{d}t = O\!\left(\frac{e^{2\alpha_j}}{b}\right).
\]

\begin{proof}
Partition the band into $O(b)$ dyadic intervals $[X,2X)$, with
$X \ge \sqrt{B}/2$. For one interval use $a_m = m^{-\sigma_j}$ at its primes
and zero elsewhere. Define
$F_\xi(v) = \sum_{v \le \ln m \le v + 1/T} a_m \xi(m)$. Its Fourier transform
is the corresponding exponential sum (up to the sign of the Fourier variable)
multiplied by the transform of an interval of length $1/T$. This multiplier has
modulus at least $c/T$ for $|t| \le T$, for an absolute $c > 0$. Plancherel
bounds the integral on this frequency range by a constant times
$T^2 \int_{\mathbb{R}} |F_\xi(v)|^2\,\mathrm{d}v$. For any fixed $v$ only an
integer interval of length $O(X/T + 1)$ can occur. Apply the large sieve there
and integrate in $v$, noting that each integer occurs for a set of $v$ of
length $1/T$. The result, summed over characters, is at most
\[
  O\!\left((X + T H^2)\sum_m |a_m|^2\right) = O(e^{2\alpha_j}),
\]
using $T H^2 = B^{13/30} = o(\sqrt{B})$ and $|a_m| \le e^{\alpha_j}/X$ on this
interval. Cauchy--Schwarz across the $O(b)$ intervals proves the first
assertion. The second follows from Plancherel directly in the band integral,
where the frequency is rescaled by $b$ and $1/y \le 2$.
\end{proof}

\medskip\noindent\textbf{Theorem 3.3 (effective phase-preserving conductor
weights).} \emph{Put $\varepsilon_0 = d^5 B^{-1/2}$ and define for
$1 < h \le H$}
\[
  e_1^{\mathrm{eff}}(h) = d^4 \sum_{3950d \le j \le 4130d}
    \sideset{}{^*}\sum_{\xi \bmod h}
    \int_{-T}^{T} \!\left(
      e^{-\Lambda_j}|P_d(S_{\xi,j}(t))|
      + 2e\varepsilon_0(|S_{\xi,j}(t)|^2 + \varepsilon_0^2)
    \right)\mathrm{d}t.
\]
\emph{Extend the weight by zero elsewhere. For effectively large $d$,}
\[
  \sum_h e_1^{\mathrm{eff}}(h) \le d^{40},
  \qquad
  \sum_{1 < h \le d^J} e_1^{\mathrm{eff}}(h) = O_{J,D}(d^{-D})
\]
\emph{for every fixed $J, D > 0$, effectively. In addition the integrand,
without the common multiplier $d^4$, dominates $e^{-\Lambda_j}|P_d(S')|$ for
every sum $S'$ obtained by deleting primes from $S_{\xi,j}(t)$ with total
change at most $\varepsilon_0$.}

\begin{proof}
The norm bound just proved and Lemma~2.2 give the pointwise domination. The
first, quadratic estimate for $P_d$ bounds the first summand by
$e|S_{\xi,j}(t)|^2$. Apply Lemma~3.2, use $\varepsilon_0 \le 1$, and count
$O(H^2)$ primitive characters in total. The weight mass is bounded by
\[
  O\!\left(d^5(e^{2\alpha_{\max}}b^2 + \varepsilon_0^3 T H^2)\right) \le d^{40}
\]
for effectively large $d$. Here
$\varepsilon_0^3 T H^2 = d^{15} B^{-16/15}$. For the small conductors
$h \le d^J$, Theorem~3.1 supplies exactly the hypotheses of Proposition~2.3 on
the entire interval $[-T,T]$: in the regular case the uniform modulus is at
most one, and in the exceptional case the approximation error is at most one.
Sum over the $O(d)$ values of $j$ and use the square-integral bound and
$\alpha_{\max} = O(\ln d)$. The first summand of the weight decreases faster
than any power of $d$ on these conductors; the perturbation summand does so too
by the explicit estimates above and $\varepsilon_0 = d^5 B^{-1/2}$. This proves
both inequalities. Neither the construction of the weight nor its proof calls
for locating an exceptional zero.
\end{proof}

\section{Transfer to a smooth-window distribution estimate}

\subsection{Effective analytic inputs}

Section~10 of \cite{Korb26} uses Siegel's theorem in the estimate~(D3).
Theorems~3.1 and~3.3 permit a proof of the distribution estimate~(D1) without
that step. We import the following components of \cite{Korb26}, with effective
constants independent of the nonprincipal form of~(D3):
\begin{itemize}
\item the density lower bound and local density comparison~(D4) from its
  Lemma~4;
\item the ordered-product comparison, Fourier smoothing formula~(D5), smoothing
  and endpoint comparisons, and principal continuous main-integral identity;
\item the large-conductor estimate with the effective weights $e_2(h)$ of
  \cite{Korb26}, and their bound $\sum_h e_2(h) \le \exp(10^7 K)$.
\end{itemize}
These are the analytical dependencies of Corollary~4.1. In particular, neither
(D1) nor the nonprincipal estimate~(D3) is imported. The integrated
estimate~(D6) is Lemma~3.2. The density $\psi$ is defined by the convolution
series in Appendix~B, with kernel $w(x) = 1/x$ on $[1/2,1]$ and zero elsewhere.

\subsection{Distribution theorem and effectivity consequence}

\medskip\noindent\textbf{Corollary 4.1 (effective distribution estimate
relative to \cite{Korb26}).} \emph{Let $M, Y, I, q, v$ have the ranges of~(D1)
in \cite{Korb26}. Thus $M^{99} \le Y \le M^{103}$, the interval
$I \subseteq [Y,2Y]$ has length $\lambda Y$ with $\lambda \ge \exp(-10^5 K)$,
$q \le M^2$, and $\gcd(v,q) = 1$. Let $\mathcal{S}$ be the set of squarefree
products of primes in the band with up to two prescribed exclusions. Define
$P_I = \int_I \psi((\ln x)/b)\,\mathrm{d}x/b$,
$E_1^{\mathrm{eff}}(q) = \sum_{h \mid q} e_1^{\mathrm{eff}}(h)$ and
$E_2(q) = \sum_{h \mid q} e_2(h)$. Under the listed effective inputs, the
distribution estimate}
\[
  \phi(q)\,|\{x \in I \cap \mathcal{S} : x \equiv v \bmod q\}|
  = P_I\!\left(1 + O_F\!\left(d^{-F} + E_1^{\mathrm{eff}}(q) + E_2(q)\right)\right)
\]
\emph{holds for every fixed $F > 0$ with effective constants, and the common
nonnegative weights satisfy all the mass bounds of Sections~7 and~10 of
\cite{Korb26}.}

\begin{proof}
Choose the integer $j$ nearest to $(\ln Y)/b$ as in~(D4), and use
$\sigma = \sigma_j$. The imported density comparison gives
$Y^{\sigma}\lambda/P_I = O(b\sqrt{d}\,e^{-\Lambda_j})$. For the smoothing width
$\eta = B^{-1/8}$, the Fourier factor in~(D5) is bounded by
$O(\lambda \min(1, (\eta|t|)^{-8}))$. These are the only normalizations needed
in the central frequency interval.

An induced character modulo $q$ differs from its primitive character of
conductor $h$ at band primes dividing $q$ and the optional exclusions. The
number of these primes is at most $4\ln M/b + 2 = O(d)$ because of the
admissible range of $(\ln Y)/b$ in~(D4). Each deleted summand has modulus at
most $e^{\alpha_j} B^{-1/2}$. For effectively large $d$ the total change is
therefore at most $\varepsilon_0$. This verifies the structural hypothesis on
deletions in Theorem~3.3 for every permitted lift. Since $b\sqrt{d} = o(d^4)$,
the normalized central contribution for each nonprincipal small conductor is
bounded by a constant times $e_1^{\mathrm{eff}}(h)$: apply the pointwise
domination and sum over its primitive characters. Each primitive character has
at most one lift to the fixed modulus $q$, and the sum over all $j$ in the
definition makes this weight common to every choice of interval. Summing over
the relevant divisors $h$ of $q$ gives $O(E_1^{\mathrm{eff}}(q))$.

For the principal character Theorem~3.1 and the deletion bound give
$|S' - Z_j| \le \delta_d = O_A(d^{-A}) + \varepsilon_0$ for arbitrary fixed
$A > 0$. One must not integrate a constant $\delta_d^3$ over an interval of
exponential length. Instead telescoping each power in the polynomial gives
directly
\[
  e^{-\Lambda_j}|P_d(S') - P_d(Z_j)|
  \le e\delta_d(|S'| + |Z_j|)^2.
\]
The square integral on the right, with the factor $\delta_d$ omitted, is
polynomial in $d$: use Lemma~3.2 for the conductor-one sum and the continuous
integral, together with
$\int_{-T}^{T} |S' - S_{1,j}|^2\,\mathrm{d}t \le 2T\varepsilon_0^2$. This
latter term is exponentially small. After multiplication by the normalizing
$O(b\sqrt{d})$, taking $A$ sufficiently large in terms of $F$ makes the
principal central error $O_F(d^{-F})$.

On the complementary frequency range, the absolute norm bound gives
$|P_d(S')| \le e^{\Lambda_j + 1}$ and $|P_d(Z_j)| \le e^{\Lambda_j}$. Each
normalized integral there is bounded using the Fourier decay. Summing over at
most $O(H^2)$ small-conductor characters (and the continuous main term) costs
\[
  O(b\sqrt{d}\,H^2 \eta^{-8} T^{-7}) = O(b\sqrt{d}\,B^{-37/30}),
\]
which is effectively negligible compared with every negative power of $d$. The
smoothing and endpoint errors are effective by the imported comparisons; the
exponential density margin and $H^2\eta = B^{-1/40}$ suffice for the
small-conductor smoothing. The smoothed principal continuous term is the
smoothed main integral by the imported identity. Restoring the original
interval and squarefree convention and adding the imported large-conductor
estimate now proves the formula. The two weighted mass bounds for
$e_1^{\mathrm{eff}}$ follow from Theorem~3.3; the $e_2$ bound is unchanged.
\end{proof}

\medskip\noindent\textbf{Corollary 4.2 (conditional effectivity of the
time--space theorem of \cite{Korb26}).} \emph{Assume the inputs of
Corollary~4.1 and the correctness and effectiveness of the remaining proofs of
\cite{Korb26}, independent of the nonprincipal estimate~(D3). Then the
conclusions $T(N) \le L_N[2/3, O(1)]$ and $S(N) \le L_N[1/3, O(1)]$ of
\cite{Korb26} hold with effective onset.}

\begin{proof}
Corollary~4.1 supplies the effective distribution estimate~(D1) and the
required common weight bounds. The stated remaining results of \cite{Korb26}
may then be applied with their effective constants and thresholds. No
assumption on the distance of a real exceptional zero from one, beyond the
classical sign and location properties used in Theorem~3.1, occurs in this
implication.
\end{proof}

\section{Dependencies and proof status}

The analytic results use classical effective zero-free regions, the local
logarithmic-derivative and Perron estimates, and the multiplicative large sieve
\cite{Khale24,Davenport,Harcos}. The effective density and smoothing inputs and
the large-conductor contribution from \cite{Korb26} are required in
Corollary~4.1; the remaining theorems of \cite{Korb26} are additionally
required in Corollary~4.2. No independent verification of the full algorithm of
\cite{Korb26} is asserted. The finite and approximation results in the
appendices have their own stated hypotheses; verifying a particular arithmetic
matrix or numerical coefficient oracle requires additional estimates. In
particular, the absolute scalar Taylor approximation does not by itself control
numerical conditioning of an orthonormal basis or quadrature of composed
functions.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.58\textwidth}@{}}
\toprule
\textbf{Result} & \textbf{Proof and dependencies} \\
\midrule
Lemmas 2.1--2.2; Proposition 2.3 & Elementary and finite estimates; explicit hypotheses in Proposition 2.3. \\
Theorem 3.1; Lemma 3.2; Theorem 3.3 & Proved from the cited classical effective analytic results. \\
Corollary 4.1 & Effective distribution estimate, relative to the listed analytic inputs of \cite{Korb26}. \\
Corollary 4.2 & Requires in addition the correctness and effectiveness of the remaining arguments of \cite{Korb26}. \\
Appendix A & Proved finite statements under the given moment, counting or occupancy hypotheses. Arithmetic specialization is conditional. \\
Appendix B & Proved scalar absolute-error bounds, not a full coefficient oracle. \\
Appendices C--D & Model-specific inequalities, not unrestricted complexity lower bounds. \\
\bottomrule
\end{tabular}
\end{table}

The mathematical proofs are given in the text. No Lean kernel verification or
independently audited formal supplement is claimed for this manuscript. No
numerical values for the effective asymptotic onset thresholds in Sections~3--4
are supplied. Citations to \cite{Korb26} refer to Hexagon preprint
\texttt{2612.04828v1} (20 December 2026). A complete independent specialist
review of these analytical arguments and the imported results remains
necessary. No priority claim is made.

\section*{Appendix A. A masked finite-moment certificate}

The following results concern finite probability spaces and weighted matrices.
Their arithmetic specialization requires independently established moment and
matrix hypotheses.

\subsection*{A.1 Pointwise certificate and mean bound}

\medskip\noindent\textbf{Theorem A.1 (masked quadratic potential).} \emph{Let
$\Omega = \{0,1\}^\ell$ have the uniform probability measure, and let
$\mathcal{B} \subseteq \Omega$ have density $\alpha_{\mathcal{B}} > 1/16$. On
$\mathcal{B}$ let $Z, Q \ge 0$, and suppose for nonnegative
$\eta_1, \eta_2, \eta_3$ that}
\[
  \mathbb{E}_{\mathcal{B}}[Z] \ge 1 - \eta_1, \qquad
  \mathbb{E}_{\mathcal{B}}[Z^2] \le 4 + \eta_2, \qquad
  \mathbb{E}_{\mathcal{B}}[Q] \le \eta_3.
\]
\emph{Define $\widetilde{\Psi}$ on $\Omega$ by}
\[
  \widetilde{\Psi}(s) =
  \begin{cases}
    Z(s) - Z(s)^2/16 - 1/2 - 8Q(s) & \text{if } s \in \mathcal{B}, \\
    0 & \text{otherwise}.
  \end{cases}
\]
\emph{If $\eta_1 + \eta_2/16 + 8\eta_3 \le 1/20$, then
$\mathbb{E}_{\Omega}[\widetilde{\Psi}] > 1/80$. Moreover,
$\widetilde{\Psi}(s) > 0$ implies}
\[
  s \in \mathcal{B}, \qquad 1/2 < Z(s) < 16, \qquad Q(s) < 7/16.
\]

\begin{proof}
The mask gives the exact equality of the global mean with the box mean
multiplied by $\alpha_{\mathcal{B}}$. Consequently
\begin{align*}
  \mathbb{E}_{\Omega}[\widetilde{\Psi}]
  &\ge \alpha_{\mathcal{B}}(1/4 - \eta_1 - \eta_2/16 - 8\eta_3) \\
  &\ge \alpha_{\mathcal{B}}/5 > 1/80.
\end{align*}
Positive potential is impossible outside $\mathcal{B}$. Inside the box,
positivity first implies $Z > 1/2$ by discarding the two nonpositive terms
$-Z^2/16$ and $-8Q$. It also implies $Z - Z^2/16 > 0$, so $Z < 16$. Finally
\[
  Z - \frac{Z^2}{16} = 4 - \frac{(Z - 8)^2}{16} \le 4.
\]
It follows that $8Q < 4 - 1/2$, which proves $Q < 7/16$.
\end{proof}

The density hypothesis holds for any four-dimensional integer box of the
following form: for each positive integer side length $U$, its binary encoding
uses $\lceil \log_2 U \rceil$ bits, and the density of $[0,U)$ among the
encoded integers exceeds $1/2$. This includes $U = 1$, for which the density is
one. Four independent coordinates give density greater than $1/16$.

\medskip\noindent\textbf{The role of the mask.} Write
$\mu = \mathbb{E}_{\mathcal{B}}[Z - Z^2/16 - 1/2 - 8Q]$. If $Z$ and $Q$ are
both extended by zero off the box but the constant term is not masked, the
resulting mean is
\[
  \alpha_{\mathcal{B}}\mu - \frac{1 - \alpha_{\mathcal{B}}}{2}.
\]
For $\mu > -1/2$ it is negative exactly when
$\alpha_{\mathcal{B}} < 1/(1 + 2\mu)$. For example, $Z = 1$, $Q = 0$ and
$\alpha_{\mathcal{B}} = 5/8$ give the strictly positive unmasked mean $11/128$.
Masking all terms avoids a potentially negative contribution outside the box.

\subsection*{A.2 An elementary product bound}

The following elementary product bound is useful in applications.

\medskip\noindent\textbf{Lemma A.2 (product bound).} For every integer
$M \ge 5$,
\[
  \prod_{m=5}^{M}\!\left(1 + \frac{4}{m^2}\right)
  \le \exp\!\left(4 \sum_{m=5}^{M} \frac{1}{m^2}\right)
  \le \exp\!\left(4 \int_{4}^{M} x^{-2}\,\mathrm{d}x\right) < e < 3.
\]

\begin{proof}
The first inequality uses $1 + t \le e^t$ and the second uses monotonicity of
$x^{-2}$. In the infinite limit the product is at most $e < 3$. Thus the
product over primes greater than three is also less than three.
\end{proof}

This estimate alone does not establish that the second moment in an arithmetic
application is bounded by the prime product.

\subsection*{A.3 Specialization to the moments stated in Preprint I}

In the notation of Lemma~5 and the Euler-product comparison in Sections~7--9 of
\cite{Korb26}, the imported arithmetic moment statements are
$\mathbb{E}Z_0 = 1 + o(1)$ and $\mathbb{E}Z_0^2 = \Gamma(u,m) + o(1)$, where
$1 \le \Gamma(u,m) \le \prod_{p > 3}(1 + 4/p^2)$ and the mean is taken on its
finite box. The product lemma above bounds the latter by $e < 3$. These moment
conclusions do not require variance concentration. If these imported estimates
are uniform and effective under Corollary~4.1 and the remaining hypotheses of
\cite{Korb26}, then for every nonnegative penalty $Q$ whose actual box mean has
an effective bound $o(1)$, the masked potential theorem applies with $Z = Z_0$
for effectively large sizes. In particular its mean on the dyadic box is larger
than $1/80$, so there exists a point with positive potential and the stated
pointwise bounds. This is a relative finite-moment implication. It does not
establish a bound for the mean of an independently constructed penalty, or the
resources required to evaluate it.

\subsection*{A.4 Conditional averages with fixed coefficient perturbations}

\medskip\noindent\textbf{Proposition A.3 (stability of greedy conditional
averaging).} \emph{Let $F : \Omega \to \mathbb{R}$ have a finite representation
$F = \sum_{j=1}^{m} c_j I_j$, where $I_j : \Omega \to \{0,1\}$. Fix dyadic
values $\hat{c}_j$ with $|\hat{c}_j - c_j| \le \varepsilon$. For every binary
prefix $\pi$ of length $k$, suppose the counts}
\[
  C_j(\pi) = |\{s \in \Omega : s \text{ extends } \pi,\, I_j(s) = 1\}|
\]
\emph{are given exactly. Put}
\[
  S(\pi) = 2^{k-\ell} \sum_{j=1}^{m} \hat{c}_j C_j(\pi).
\]
\emph{A leaf $s_\star$ obtained by recursively choosing a child with the larger
value of $S$ satisfies}
\[
  F(s_\star) \ge \mathbb{E}_{\Omega}[F] - 2m\varepsilon.
\]

\begin{proof}
Define $\hat{F} = \sum_{j=1}^{m} \hat{c}_j I_j$. For every point $s$,
$|\hat{F}(s) - F(s)| \le m\varepsilon$, by the triangle inequality and
$|I_j(s)| \le 1$. The number of completions of a prefix of length $k$ is
$2^{\ell - k}$. Thus $S(\pi)$ is exactly the conditional mean of $\hat{F}$ on
that prefix. In particular, whenever $k < \ell$,
\[
  2S(\pi) = S(\pi 0) + S(\pi 1),
\]
so the larger child has value at least $S(\pi)$. By induction along the chosen
path, $\hat{F}(s_\star) = S(s_\star) \ge S(\emptyset) = \mathbb{E}[\hat{F}]$.
The uniform perturbation estimate bounds the difference between $\hat{F}$ and
$F$ at the leaf and at the initial mean, giving the conclusion.
\end{proof}

In the masked theorem, if $F = \widetilde{\Psi}$ and
$m\varepsilon \le 1/320$, the proposition guarantees $F(s_\star) > 1/160$. The
error does not have a factor proportional to the number of bits, because the
same perturbed coefficients define all the prefix averages. This is a finite
conditional statement: obtaining the counts, representing the required
indicators, and certifying the coefficient error budget are separate problems,
for which the proposition claims no complexity guarantee.

\subsection*{A.5 Centering under an approximate product law}

\medskip\noindent\textbf{Lemma A.4 (second moment under pairwise
total-variation control).} \emph{Let $\mathcal{R}$ be a finite index set. For
each $r \in \mathcal{R}$ let $\nu_r \ge 0$ and let $X_r$ take values in
$[0,d]$. For every $r$ fix a model law on $[0,d]$ of mean $m_r$; assume that,
for distinct $r,s$, the actual joint law of $(X_r,X_s)$ has total-variation
distance at most $\delta$ from the product of their two model laws. Then}
\[
  \mathbb{E}\!\left[\left(\sum_r \nu_r (X_r - m_r)\right)^2\right]
  \le d^2 \sum_r \nu_r^2 + 2\delta d^2 \left(\sum_r \nu_r\right)^2.
\]

\begin{proof}
Each centered variable has absolute value at most $d$. For distinct indices the
test function $(x - m_r)(y - m_s)$ is bounded in absolute value by $d^2$ and
has mean zero under the product law, by independence and the model centering.
With the convention that total variation is half the $\ell^1$ distance, its
actual mean has absolute value at most $2\delta d^2$. Expanding the square and
bounding the diagonal terms by $d^2 \sum_r \nu_r^2$ gives the result.
\end{proof}

This lemma requires pairwise approximation to the indicated product laws, not
equality of the actual finite-box mean and a model mean. The quantities $m_r$
are model expectations. If both expressions on its right tend effectively to
zero in an application, then the centered weighted second moment tends
effectively to zero as well. Any arithmetic application must separately
establish the stated distribution hypotheses.

\subsection*{A.6 A weighted deletion estimate}

The normalization of a squared error cannot be justified merely by a bound on
the number of nonzero coordinates per column. The following finite lemma makes
an additional occupancy assumption explicit.

\medskip\noindent\textbf{Lemma A.5 (weighted deletion with residue-class
occupancy).} \emph{Take a contiguous interval of $A$ integer marks, and choose
a set $E$ of its deleted marks. For each mark $a$ let $w_a \in [0,W]$ and let
$u_a$ be a vector with $q$ designated real coordinates of absolute value at
most $H_0$, and finitely many designated finite coordinates taking values in
$\{0,1\}$, at most $k$ of which can be nonzero. Each finite coordinate $j$ is
supported on one residue class modulo a prime $r_j \le B$. Assume $A \ge B^2$
and that distinct finite coordinates of the same prime have disjoint support.
Associate to every finite coordinate $j$ a positive weight $\nu_j \ge 1/r_j$.}

\emph{Put $D = A^{-1}\sum_{a \in E} w_a u_a u_a^{\top}$. Define
$\omega_{jj} = \nu_j$ for finite diagonal entries. For distinct finite
coordinates define $\omega_{jk} = \nu_j\nu_k$; for a mixed entry use the weight
$\nu_j$ of its finite coordinate, and for a real--real entry use
$\omega_{jk} = 1$. Then}
\[
  \sum_{j,k} \frac{|D_{jk}|^2}{\omega_{jk}}
  \le 2W^2 \max(1,H_0^2)(q H_0 + k)^2 \frac{|E|}{A}.
\]

\begin{proof}
For any residue class modulo an integer $R \le B^2$, at most
$A/R + 1 \le 2A/R$ of the marks belong to the class. In the case of two
distinct primes, the Chinese remainder theorem identifies their simultaneous
incidence with one residue class modulo their product (or a subset of that
class). Distinct finite coordinates at the same prime contribute zero by
disjointness. For the other cases use $R = 1$ for real--real entries, the
single prime for a finite diagonal or mixed entry, and the product of the two
primes for distinct-prime finite entries. The entrywise bounds following from
these occupancy counts are
\[
  \frac{|D_{jk}|}{\omega_{jk}} \le 2W \max(1,H_0^2).
\]
For example, for two distinct primes $|D_{jk}| \le 2W/(r_j r_k)$ while
$\omega_{jk} \ge 1/(r_j r_k)$. A mixed entry has numerator bounded by
$2W H_0/r_j$ and denominator at least $1/r_j$; a finite diagonal has the bound
$2W/r_j$ before normalization. Absolute summation over all entries gives
\begin{align*}
  \sum_{j,k} |D_{jk}|
  &\le \frac{1}{A} \sum_{a \in E} w_a \left(\sum_j |u_{aj}|\right)^2 \\
  &\le W (q H_0 + k)^2 \frac{|E|}{A}.
\end{align*}
Multiplying this inequality by the uniform upper bound for
$|D_{jk}|/\omega_{jk}$ proves the claimed quadratic estimate.
\end{proof}

For matrices with positive entry weights $\omega_{jk}$, the weighted squared
norm $\sum_{j,k} |D_{jk}|^2/\omega_{jk}$ is the Euclidean squared norm of the
array after dividing each entry by $\sqrt{\omega_{jk}}$. Consequently an
additional comparison error can be combined with a deletion error by the usual
triangle inequality. If finite diagonal errors have a bound
$\sum_j |\Delta_{jj}|^2/\nu_j \le E_0$ and the total finite weight has bound
$\sum_j \nu_j \le M_0$, weighted Cauchy--Schwarz gives
$\sum_j |\Delta_{jj}| \le \sqrt{E_0 M_0}$.

The matrix lemma provides a conditional normalization argument. Its application
requires verification of the occupancy hypotheses for the actual matrix; no
resource bound for an arithmetic procedure is inferred from this lemma.

\section*{Appendix B. A half-interval Taylor theorem for a convolution density}

This section concerns an isolated real and complex analytic approximation
problem. Its conclusions do not include a complexity bound for any family of
quadrature integrals or any complete number-theoretic coefficient oracle.

\subsection*{B.1 Convolution identity and analytic blocks}

Let $w(x) = 1/x$ on $[1/2,1]$ and $w(x) = 0$ outside that interval. Put
\[
  \psi(x) = \sum_{j \ge 1} \frac{w^{*j}(x)}{j!}.
\]
Here $*$ denotes additive convolution on $\mathbb{R}$. The sum is locally
finite since the $j$-fold convolution is supported in $[j/2,j]$. Values
assigned to $w$ at its two endpoints are immaterial to convolution integrals.
Multiplication by $x$ is the sum of the $j$ integration variables, so symmetry
gives $x w^{*j}(x) = j((xw) * w^{*(j-1)})(x)$ for $j \ge 2$, where
$(xw)(t) = t w(t)$. Consequently
\[
  x\psi(x) = x w(x) + \int_{1/2}^{1} \psi(x - t)\,\mathrm{d}t.
\]
Thus $\psi = 0$ on $x < 1/2$, and $\psi(x) = 1/x$ on $1/2 < x < 1$. For $x > 1$
the integral term is continuous, since it is an integral of a locally
integrable function over a moving interval. In particular $\psi(1^+) = 0$,
whereas $\psi(1^-) = 1$. There is also a jump at $1/2$. Point values at these
breakpoints will always be specified by one-sided limits.

For an integer $k \ge 0$, let $m_k = (2k+1)/4$, and write
$F_k(u) = \psi(m_k + u)$ on the open real block $|u| < 1/4$. The two initial
functions are $F_0 = 0$ and $F_1(u) = (3/4 + u)^{-1}$. For $k \ge 2$ the delay
identity gives on the open block
\[
  (m_k + u) F_k'(u) + F_k(u) = F_{k-1}(u) - F_{k-2}(u).
\]
Indeed $x > 1$ there and differentiating the integral with moving endpoints is
valid inside the block, where the shifted arguments do not cross a breakpoint.
Put $L_2 = 0$ and $L_k = F_{k-1}(1/4)$ for $k \ge 3$, using the continuous
extensions from the blocks. Integration yields
\[
  F_k(u) = \frac{(m_k - 1/4) L_k + \int_{-1/4}^{u} (F_{k-1}(v) - F_{k-2}(v))\,\mathrm{d}v}{m_k + u}.
\]
Inductively this formula defines a holomorphic continuation of each block to
the disk $|u| < 3/4$: both preceding functions are holomorphic there, the
integral is path-independent, and $m_k + u$ does not vanish in the disk. Its
restriction to the real block has the correct boundary value and solves the
stated first-order equation. No claim is made that the analytic continuations
of different blocks agree across their boundaries.

\medskip\noindent\textbf{Lemma B.1 (uniform block norm).} \emph{If
$M_k = \sup_{|u| \le 2/3} |F_k(u)|$, then $M_k \le 16 \cdot 2^k$ for every
$k \ge 0$.}

\begin{proof}
The straight segment from $-1/4$ to any $|u| \le 2/3$ has length at most
$11/12$ and lies in the disk. Hence, for $k \ge 2$,
\[
  M_k \le \frac{(m_k + 2/3) M_{k-1} + (11/12) M_{k-2}}{m_k - 2/3}.
\]
For $k = 2$ this formula is an upper bound because $L_2 = 0$; for larger $k$
use $|L_k| \le M_{k-1}$. Now $M_0 = 0$, $M_1 \le 12$, and successive
substitution gives
\[
  M_2 < 40, \qquad M_3 < 100, \qquad M_4 < 210,
\]
so the claimed bound holds through $k = 4$. For larger $k$, substituting the
inductive bounds reduces the assertion to
\[
  \frac{m_k + 2/3}{2} + \frac{11}{48} \le m_k - \frac{2}{3},
\]
which holds once $m_k \ge 59/24$, in particular for $k \ge 5$.
\end{proof}

\subsection*{B.2 Taylor coefficients and a uniform truncation bound}

Write $F_k(u) = \sum_{r \ge 0} a_{k,r} u^r$. Cauchy's estimate on the disk of
radius $2/3$ and the block lemma give the explicit bounds
\[
  |a_{k,r}| \le 16 \cdot 2^k (3/2)^r,
  \qquad
  \left|\sum_{r \ge R} a_{k,r} u^r\right| \le \frac{128}{5} \cdot 2^k (3/8)^R
\]
for $|u| \le 1/4$. Thus the asserted coefficient growth follows from a bound on
the function, not merely from the distance to its possible singularities.

For $k \ge 2$, coefficient comparison in the differential equation gives
\[
  m_k (r + 1) a_{k,r+1} + (r + 1) a_{k,r} = a_{k-1,r} - a_{k-2,r}.
\]
For numerical stability on the real block, let $t_{k,r} = 4^{-r} a_{k,r}$,
$q_k = 1/(4m_k) \le 1/5$, and define $d_{k,0} = 0$ and
\[
  d_{k,r+1} = q_k\!\left(\frac{t_{k-1,r} - t_{k-2,r}}{r + 1} - d_{k,r}\right).
\]
Then $t_{k,r} = (-q_k)^r t_{k,0} + d_{k,r}$, and the boundary value at
$u = -1/4$ determines the coefficient
\[
  t_{k,0} = (1 - q_k)\!\left(L_k - \sum_{r \ge 1} (-1)^r d_{k,r}\right).
\]
The geometric sum used here is $\sum_{r \ge 0} q_k^r = 1/(1 - q_k)$, so there
is no small divisor. All infinite sums converge absolutely. The basis blocks
have $t_{0,r} = 0$ and $t_{1,r} = (4/3)(-1/3)^r$.

\subsection*{B.3 A finite-precision error theorem}

\medskip\noindent\textbf{Theorem B.2 (absolute Taylor approximation).}
\emph{Let $R \ge 1$ and $p \ge 1$ be integers, and set $\eta = 2^{-p}$ and
$\theta = 3/8$. Store the first $R$ scaled coefficients of each block as dyadic
rationals, using the recurrence above with the boundary and inhomogeneous sums
truncated at $R$. Each displayed recurrence or scalar multiplication followed
by rounding may be evaluated with exact rational arithmetic on its current
finite operands and rounded once with absolute error at most $\eta$. Then there
is an absolute effective constant $C$ such that the resulting polynomials
$\hat{F}_k(u) = \sum_{0 \le r < R} \hat{t}_{k,r}(4u)^r$ satisfy}
\[
  \sup_{|u| \le 1/4,\, u \in \mathbb{R}} |\hat{F}_k(u) - F_k(u)|
  \le C \cdot 4^k (\theta^R + R\eta).
\]
\emph{The constants and bounds are independent of $k, R, p$. Only the last two
completed blocks and the current arrays are needed. The isolated coefficient
calculation through block $k$ has bit time and workspace polynomial in
$k, R, p$; the displayed inequality is for the polynomial with the stored
coefficients, not for uncharged evaluation on unspecified real inputs.}

\begin{proof}
Round each exact initial coefficient to within $\eta$. For $k \ge 2$
approximate $L_k$ by zero if $k = 2$, and otherwise by the exactly summed
stored coefficients of block $k - 1$. Define the error
\[
  E_k = \sum_{0 \le r < R} |\hat{t}_{k,r} - t_{k,r}|,
\]
and let $D_k$ be the analogous accumulated error of the first $R$ inhomogeneous
coefficients $d_{k,r}$. Addition of dyadics with common denominator is exact.
Summing the absolute error inequalities for the inhomogeneous recurrence yields
\[
  D_k \le \frac{q_k}{1 - q_k}(E_{k-1} + E_{k-2}) + \frac{R\eta}{1 - q_k}.
\]
Let $A_k$ be the absolute error in the truncated boundary value. The
coefficient estimate gives $A_k \le E_{k-1} + C_1 2^k \theta^R$ (with
$A_2 = 0$). Moreover $d_{k,r} = t_{k,r} - (-q_k)^r t_{k,0}$ and
$|t_{k,r}| \le 16 \cdot 2^k \theta^r$, so the omitted exact inhomogeneous tail
is bounded by $C_2 2^k \theta^R$. The formula for the new constant coefficient
therefore gives
\[
  |\hat{t}_{k,0} - t_{k,0}|
  \le (1 - q_k)(A_k + D_k + C_2 2^k \theta^R) + \eta.
\]
After calculating this constant, calculate the remaining scaled coefficients
directly from
\[
  t_{k,r+1} = q_k\!\left(\frac{t_{k-1,r} - t_{k-2,r}}{r + 1} - t_{k,r}\right),
\]
rounding once per step. The same summed error inequality now implies
\[
  E_k \le \frac{|\hat{t}_{k,0} - t_{k,0}| + q_k(E_{k-1} + E_{k-2}) + R\eta}{1 - q_k}.
\]
Substituting the preceding bounds and using $q_k/(1 - q_k) \le 1/4$ gives, for
an absolute constant $C_3$,
\[
  E_k \le \frac{3}{2} E_{k-1} + \frac{1}{2} E_{k-2} + C_3 (2^k \theta^R + R\eta).
\]
The initial estimates are $E_0 = 0$, $E_1 \le R\eta$. Induction, using
$3/(2 \cdot 4) + 1/(2 \cdot 4^2) < 1$, gives
$E_k \le C_4 4^k (\theta^R + R\eta)$ for an absolute effective $C_4$. Since
$|4u| \le 1$, the polynomial error from the first $R$ coefficients is at most
$E_k$, and adding the exact Taylor tail proves the assertion. The recurrences
perform only $O(kR)$ scalar operations after initialization. The displayed norm
and error estimates bound the sizes of all calculated dyadic numerators by a
polynomial number of bits in $k, R, p$; each intermediate rational division at
block $k$ has additional denominators of bit length $O(\log(2 + k + R))$. The
initial coefficients use integers of $O(R)$ bits. Hence straightforward integer
arithmetic gives the stated polynomial resource bounds.
\end{proof}

\subsection*{B.4 Limits of the approximation result}

The error estimate is absolute. A relative estimate on a set of arguments
requires a uniform positive lower bound there for the corresponding real block
values; in particular, no global relative estimate can hold near $1^+$, where
$\psi$ tends to zero. The result also does not give a quadrature rate for
composed functions involving $\psi$, or control of a numerically obtained
orthonormal basis. Those steps require, respectively, uniform complex-domain
norm and denominator bounds for the actual integrands, and quantitative lower
eigenvalue or equivalent stability estimates for the actual Gram matrices.
Bounds on the positions of real breakpoints alone cannot supply either
guarantee. No complete coefficient-evaluation or polynomial-space search
theorem is inferred from this local approximation result.

\section*{Appendix C. A shared-cutoff resource model}

The following statements concern an exhaustive prime scan and an explicit
resident integer certificate. They apply only to models with the stated costs.
Put $L = \ln N$, and let $L$ tend to infinity.

\subsection*{C.1 A lower bound for an exhaustive scan}

\medskip\noindent\textbf{Proposition C.1 (prime-scan cost).} Let
$d = \Theta((L/\ln L)^{1/3})$, $M = \lceil N^{1/d} \rceil$ and
$Z = \lfloor M^{1/8} \rfloor$. A mandatory exhaustive prime-divisibility scan
through $Z$, on inputs without prime factors at most $Z$, requires, on an
infinite family of input sizes, at least
\[
  \exp\!\left(\Omega(L^{2/3}(\ln L)^{1/3})\right).
\]

\begin{proof}
By Bertrand's postulate, infinitely many inputs have the form $N = pq$ with
distinct primes $p < q < 2p$ and $p$ tending to infinity. They satisfy
$\ln p = L/2 + O(1)$ and $\ln Z = L/(8d) + o(1)$; hence both prime factors
exceed $Z$ for sufficiently large $p$. The prescribed scan must examine all
$\pi(Z)$ primes up to $Z$. Since each examination costs at least one operation,
the prime number theorem gives the asserted lower bound along this infinite
family from $\ln \pi(Z) = (1 + o(1))\ln Z$.
\end{proof}

\subsection*{C.2 Trade-off with an explicit resident certificate}

\medskip\noindent\textbf{Proposition C.2 (shared-cutoff trade-off).} Consider
a family with a common cutoff $U \ge 8$. Suppose worst-case time $T$ dominates
an execution of a complete prime scan through $U$, and worst-case workspace $S$
dominates an execution in which the full positive integer certificate
\[
  V = D!\,E, \qquad E \ge 1, \qquad D = 2(2CJ)^J,
  \qquad C \ge 1, \qquad J = \lceil L/\ln U \rceil
\]
is resident in counted work storage. Here $C, D, J, E$ are positive integers.
Worst-case quantities may refer to different inputs at the same size, with
logarithmic input sizes comparable asymptotically. If $\ln T = o(L)$ then
\[
  (\ln T)(\ln S) = \Omega\!\left(L \ln\!\left(\frac{L}{\ln T}\right)\right).
\]
Consequently a workspace bound $\ln S = O(L^{1/3}(\ln L)^{2/3})$ in this model
implies $\ln T = \Omega(L^{2/3}(\ln L)^{1/3})$.

\begin{proof}
Write $x = \ln T$, $y = \ln S$ and $z = \ln U$. The scan and the prime number
theorem imply $x \ge cz$ for a fixed positive constant $c$ (also for bounded
$U \ge 8$, by adjusting $c$). From $D! \ge 2^{D-1}$, the binary length of $V$
is at least $D$, so $y \ge \ln D \ge J\ln J$. If $x = o(L)$, also $z = o(L)$;
since $J \ge L/z$, monotonicity of $t\ln t$ for $t \ge 1$ gives
\[
  xy \ge c L \ln(L/z) = \Omega(L \ln(L/x)).
\]
For the consequence, set $R = L^{2/3}(\ln L)^{1/3}$. On sizes with $x \ge R$
the assertion holds directly. On sizes with $x < R$, we have
$\ln(L/x) \ge \ln(L/R) \ge (1/4)\ln L$ for large $L$, and the product bound
with $y = O(L^{1/3}(\ln L)^{2/3})$ yields $x = \Omega(R)$. If $x$ is not
sublinear over the entire family, the same product-bound argument applies along
the subsequence $x < R$, on which $x = o(L)$.
\end{proof}

These inequalities concern full enumeration and the cost of a resident integer
representation. They give no lower bound for a different outer procedure or for
symbolic representations of certificates.

\section*{Appendix D. Elementary bounds in abstract models}

The following results concern a sequence, an additive weighted tree cost, and a
specified real-valued formula. No identification of these models with all
arithmetic networks or their running times is claimed.

\subsection*{D.1 A convergent series and its boundary}

\medskip\noindent\textbf{Proposition D.1 (series).} For $a \ge 0$ and positive
integer $h$, set
\[
  G_h(a) = \sum_{j=1}^{h} \frac{a^2 - 1}{a^{2j} - 1},
\]
with the continuous extension $1/j$ for each summand at $a = 1$. Then: for
$a > 1$ the series converges as $h$ tends to infinity; for $a = 1$ it equals
the harmonic sum; and for $0 \le a < 1$ it is $(1 - a^2)h + O_a(1)$. At $a = 2$
one has the explicit uniform bound $G_h(2) < 19/15$.

\begin{proof}
At $a = 1$ the limit follows from
$a^{2j} - 1 = (a^2 - 1)\sum_{i=0}^{j-1} a^{2i}$. For $a > 1$, each term is at
most $a^{-2(j-1)}$, by the same identity. For $0 \le a < 1$, use
\[
  \frac{a^2 - 1}{a^{2j} - 1}
  = (1 - a^2) + (1 - a^2)\frac{a^{2j}}{1 - a^{2j}}.
\]
The series of the second terms converges (it vanishes for $a = 0$, and
otherwise is geometrically majorized). For $a = 2$ and $j \ge 2$, the summand
$3/(4^j - 1)$ is at most $(16/5)4^{-j}$. Consequently
\[
  G_h(2) \le 1 + \frac{16}{5} \sum_{j=2}^{h} 4^{-j}
  = \frac{19}{15} - \frac{4}{15 \cdot 4^{h-1}} < \frac{19}{15}.
\]
The comparison with the geometric sum is valid also for $h = 1$, with an empty
sum.
\end{proof}

This proposition does not establish a bound for an arbitrary-depth contraction:
such a conclusion would additionally require a theorem identifying the actual
recursive costs with the series.

\subsection*{D.2 A weighted binary-tree inequality}

\medskip\noindent\textbf{Proposition D.2 (weighted depth).} Let a finite binary
tree have leaves of depths $\ell_1, \dots, \ell_m$ and positive weights
$d_1, \dots, d_m$. Put $W = \sum_j d_j$ and $\Delta = \max_j d_j$. Then
\[
  \sum_j d_j \ell_j \ge W \log_2(W/\Delta).
\]

\begin{proof}
Write $p_j = d_j/W$. Kraft's inequality gives
$C = \sum_j 2^{-\ell_j} \le 1$ (with equality for a full binary tree). Put
$q_j = 2^{-\ell_j}/C$. The relative entropy inequality for the probability
vectors $p$ and $q$ yields
\[
  \sum_j p_j \ell_j \ge -\sum_j p_j \log_2 p_j - \log_2 C
  \ge \log_2(W/\Delta),
\]
since $p_j \le \Delta/W$. Multiply by $W$.
\end{proof}

In the additive padded-tree model in which each edge is charged the total leaf
weight below it, the cost equals $\sum_j d_j \ell_j$ by double counting each
leaf's path to the root. The proposition is therefore a lower bound on that
precisely defined cost. Applying it to physical wires requires a separate
representation hypothesis; an unrestricted multiplication network need not have
this cost model.

\subsection*{D.3 Exact asymptotics of a fixed abstract cost formula}

\medskip\noindent\textbf{Proposition D.3 (real-valued optimization).} Fix
$c_1 > 0$, $\kappa \in [0,1]$, and $\lambda > 0$. For positive real parameters
$r_b, r_g, u$ subject to $u r_g \le c_1\lambda$, let
\[
  \rho = \min(r_b, r_g/2, \lambda/10), \qquad
  F_\kappa = \frac{1 + r_b^\kappa/\sqrt{u}}{\sqrt{\rho}}.
\]
Then as $\lambda$ tends to infinity, the infimum of $F_\kappa$ in this abstract
real-valued domain equals
\[
  \Theta_{\kappa, c_1}\!\left(\lambda^{-1/(2(2\kappa + 1))}\right).
\]
For $\kappa = 1$ one has, for every admissible triple, the exact inequality
$8 c_1 \lambda F_1^6 \ge 729$.

\begin{proof}
From $r_b \ge \rho$ and $u \le c_1\lambda/(2\rho)$, put
$a = \sqrt{2/(c_1\lambda)}$ to obtain
\[
  F_\kappa \ge g_\kappa(\rho), \qquad
  g_\kappa(t) = t^{-1/2} + a t^\kappa, \qquad 0 < t \le \lambda/10.
\]
For $\kappa > 0$ the derivative vanishes only at
$t_* = (1/(2\kappa a))^{2/(2\kappa + 1)}$. The derivative is negative below
that value and positive above it, and $t_* = o(\lambda)$, so the minimum is
attained there for sufficiently large $\lambda$. Its value is
$(1 + 1/(2\kappa)) t_*^{-1/2}$. For $\kappa = 0$ the function is decreasing and
its minimum on the permitted interval is at $t = \lambda/10$, with value
$\Theta(\lambda^{-1/2})$. For each permitted $t$ the lower formula is an
equality at the real triple $r_b = t$, $r_g = 2t$, $u = c_1\lambda/(2t)$. This
establishes the infimum in the stated real domain. Finally, when $\kappa = 1$
put $A = \rho^{-1/2}/2$ and $B = a\rho$. The identity
\[
  (2A + B)^3 - 27 A^2 B = (A - B)^2 (8A + B) \ge 0
\]
yields $F_1^3 \ge 27a/4$. Squaring and using $a^2 = 2/(c_1\lambda)$ proves the
claimed exact inequality.
\end{proof}

The algebraic exponent $1/3 - 1/(2(2\kappa + 1))$ has its zero at
$\kappa = 1/4$. This is an exact property of the specified formula only. The
model fixes its cost equation rather than inferring that equation from an upper
bound on wires. Neither the exponent nor its zero is an algorithmic lower bound
or an optimality statement about factorization.

\end{document}